\documentclass[12pt]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=1in]{geometry}
\usepackage{booktabs,graphicx}
\usepackage{tikz}
\usetikzlibrary{arrows.meta}
\usepackage[hidelinks]{hyperref}

\theoremstyle{plain}
\newtheorem{definition}{Definition}[section]
\newtheorem{theorem}[definition]{Theorem}
\newtheorem{example}{Example}[section]
\theoremstyle{remark}
\newtheorem{remark}[definition]{Remark}
\newcommand{\R}{\mathbb{R}}
\newcommand{\T}{\mathsf{T}}
\newcommand{\vA}{\mathbf{A}}
\newcommand{\vw}{\mathbf{w}}
\newcommand{\vx}{\mathbf{x}}
\newcommand{\vy}{\mathbf{y}}
\newcommand{\vz}{\mathbf{z}}
\newcommand{\vs}{\mathbf{s}}
\newcommand{\vzero}{\mathbf{0}}

\title{Efficient weight vectors from incomplete pairwise comparison matrices}
\author{D\'{a}vid Papp, S\'{a}ndor Boz\'{o}ki}
\date{}
\begin{document}
\maketitle

\begin{abstract}
Incomplete pairwise comparison matrices are applied in preference modelling, multi-criteria decision making and ranking. A weight vector is called ef{\kern0pt}f{\kern0pt}icient if it cannot be dominated:  no other weight vector is at least as good in approximating 
the elements of the pairwise comparison matrix, and strictly better in at least one position.
Ef{\kern0pt}f{\kern0pt}iciency and its characterization by the strong connectedness of the 
Blanquero, Carrizosa and Conde graph is generalized to the incomplete case.
A linear program is written to find a dominating ef{\kern0pt}f{\kern0pt}icient weight vector. \\

This preliminary version was submitted to arxiv on October 20, 2026 (submit/8257437) but it is still \textit{on hold}.

\end{abstract}

\section{Introduction}
A decision maker's preferences among $n$ alternatives are commonly quantified by a \emph{pairwise comparison matrix} (PCM), an $n\times n$ matrix $\vA=(a_{ij})$ with positive entries satisfying
\[
 a_{ji}=1/a_{ij}\qquad (i,j\in[n]),
 \qquad [n]:=\{1,\ldots,n\}.
\]
The entry $a_{ij}$ quantifies the preference ratio of alternative $i$ to alternative $j$. The weighting problem seeks a positive vector whose component ratios approximate the entries of $\vA$. In its multiobjective form, the problem is
\begin{equation}\label{eq:WeightingProblemComplete}
 \min_{\vw\in\R_{++}^n}
 \left(\left|\frac{w_i}{w_j}-a_{ij}\right|\right)_{1\leq i,j\leq n}.
\end{equation}

We consider the setting in which some comparisons are unknown. An \emph{incomplete pairwise comparison matrix} (IPCM) is a pair $(E,\vA)$, where $E\subseteq[n]\times[n]$ is the set of known comparisons and $a_{ij}>0$ is specified only for $(i,j)\in E$. We assume
\[
 (i,j)\in E\iff(j,i)\in E,
 \qquad a_{ji}=1/a_{ij}\quad ((i,j)\in E).
\]
Diagonal entries, if included, are equal to one and contribute identically zero objectives. The incomplete weighting problem is
\begin{equation}\label{eq:WeightingProblem}
 \min_{\vw\in\R_{++}^n}
 \left(\left|\frac{w_i}{w_j}-a_{ij}\right|\right)_{(i,j)\in E}.
\end{equation}
All comparisons in this paper, including dominance comparisons, refer only to known entries. Scaling a positive weight vector does not change any objective value.

\begin{definition}[Dominance and efficiency]\label{def:Efficient}
For $\vw,\vw'\in\R_{++}^n$, we say that $\vw'$ \emph{dominates} $\vw$ if
\begin{equation}\label{def:DefinitionEfficientProperty1}
 \left|a_{ij}-\frac{w'_i}{w'_j}\right|
 \leq \left|a_{ij}-\frac{w_i}{w_j}\right|
 \qquad ((i,j)\in E),
\end{equation}
and at least one inequality is strict. A positive weight vector is \emph{efficient}, or \emph{Pareto optimal}, for \eqref{eq:WeightingProblem} if no positive weight vector dominates it.
\end{definition}

\subsection{Internal efficiency and logarithmic reformulation}
The following notion is adapted from Boz\'oki and F\"ul\"op \cite{BozokiFulop2018}.
\begin{definition}[Internal dominance and internal efficiency]
A vector $\vw'\in\R_{++}^n$ \emph{internally dominates} $\vw\in\R_{++}^n$ if, for every $(i,j)\in E$,
\begin{align*}
 a_{ij}\leq w_i/w_j&\ \Longrightarrow\quad
 a_{ij}\leq w'_i/w'_j\leq w_i/w_j,\\
 a_{ij}\geq w_i/w_j&\ \Longrightarrow\quad
 a_{ij}\geq w'_i/w'_j\geq w_i/w_j,
\end{align*}
and $w'_i/w'_j\neq w_i/w_j$ for at least one known comparison. A vector is \emph{internally efficient} if no positive vector internally dominates it.
\end{definition}

Set
\[
 y_i=\ln w_i\quad(i\in[n]),\qquad
 b_{ij}=\ln a_{ij}\quad((i,j)\in E).
\]
Throughout the paper, $\vy=\ln\vw$ denotes componentwise logarithms. The logarithmic approximation problem is
\begin{equation}\label{eq:LogProblem}
 \min_{\vy\in\R^n}
 \bigl(|y_i-y_j-b_{ij}|\bigr)_{(i,j)\in E}.
\end{equation}
Internal dominance for this problem means moving every difference $y_i-y_j$ towards $b_{ij}$ without crossing it, with a strict change for at least one known comparison.

\begin{theorem}\label{thm:internal}
A positive weight vector is efficient for \eqref{eq:WeightingProblem} if and only if it is internally efficient. Moreover, $\vw$ is efficient for \eqref{eq:WeightingProblem} if and only if $\vy=\ln\vw$ is efficient for \eqref{eq:LogProblem}.
\end{theorem}
\begin{proof}
Internal dominance implies dominance immediately. Conversely, suppose that $\vw'$ dominates $\vw$, and write $\vy'=\ln\vw'$. For a known comparison, put $q=w_i/w_j$, $q'=w'_i/w'_j$, and $a=a_{ij}$. The inequality $|q'-a|\leq|q-a|$ implies
\[
 q>a\ \Longrightarrow\ q'\leq q,\qquad
 q<a\ \Longrightarrow\ q'\geq q,\qquad
 q=a\ \Longrightarrow\ q'=a.
\]
At an objective with a strict improvement, the corresponding first or second inequality is strict. Because logarithms are strictly increasing, the same directional statements hold for $y'_i-y'_j$ relative to $y_i-y_j$.

Consider $\vy(t)=(1-t)\vy+t\vy'$ and $\vw(t)=\exp\vy(t)$. There are only finitely many known comparisons. Consequently, for sufficiently small $t>0$, every difference $y_i(t)-y_j(t)$ lies between $y_i-y_j$ and $b_{ij}$: differences initially equal to $b_{ij}$ remain equal, and the others have not crossed their targets. At least one difference changes strictly towards its target. Thus $\vw(t)$ internally dominates $\vw$. This proves the first assertion.

The same interpolation argument, now applied directly to the affine residuals $y_i-y_j-b_{ij}$, shows that efficiency and internal efficiency are also equivalent for \eqref{eq:LogProblem}. Finally, taking logarithms preserves each interval between a ratio and its target, and preserves strict movement within that interval. Hence internal dominance in the ratio formulation is equivalent to internal dominance in the logarithmic formulation. Combining these facts proves the second assertion.
\end{proof}

\begin{remark}
The equivalence concerns efficient vectors; it does not assert that every pairwise dominance relation is preserved by replacing ratio errors with logarithmic errors. Monotonicity of the logarithm alone would not justify such an assertion about absolute errors.
\end{remark}

\begin{example}\label{example:0a}
Consider four criteria and the IPCM
\[
 \vA=\begin{pmatrix}
 1&*&4&9\\
 *&1&7&5\\
 1/4&1/7&1&4\\
 1/9&1/5&1/4&1
 \end{pmatrix},
 \qquad
 \vw=\begin{pmatrix}
 0.405905412088942\\
 0.434815980192841\\
 0.110300013786590\\
 0.048978593931627
 \end{pmatrix}.
\]
Here $*$ denotes an unknown entry, and
\[
 E=\{(i,j)\in[4]^2:(i,j)\notin\{(1,2),(2,1)\}\}.
\]
The displayed vector is a given positive test vector, normalized by $\sum_i w_i=1$. An incomplete matrix does not itself have a principal eigenvector in the usual matrix sense; no completion or eigenvector procedure is assumed here. All subsequent numerical calculations use the displayed entries of $\vw$.

The ratios on known comparisons are
\begin{equation}\label{example:0awiperwj}
 \left[\frac{w_i}{w_j}\right]_{E}\approx
 \begin{pmatrix}
 1&*&3.680012&8.287404\\
 *&1&3.942121&8.877674\\
 0.271738&0.253671&1&2.252004\\
 0.120665&0.112642&0.444049&1
 \end{pmatrix}.
\end{equation}
The notation $[\cdot]_E$ means that only known comparisons are displayed; the ratios at the starred positions exist but are not objectives.
Since $w_1/w_3<4$ and $w_1/w_4<9$, increasing the first weight can improve both comparisons. Define
\[
 \widehat{\vw}=(9w_4,w_2,w_3,w_4)^\T,
 \qquad 9w_4=0.440807345384643,
 \qquad
 \vw'=\frac{\widehat{\vw}}{\sum_i\widehat w_i}.
\]
Then
\[
 \vw'\approx\begin{pmatrix}
 0.425941175\\0.420151868\\0.106580160\\0.047326797
 \end{pmatrix},
 \qquad
 \left[\frac{w'_i}{w'_j}\right]_{E}\approx
 \begin{pmatrix}
 1&*&\mathbf{3.996440}&\mathbf{9}\\
 *&1&3.942121&8.877674\\
 \mathbf{0.250223}&0.253671&1&2.252004\\
 \mathbf{1/9}&0.112642&0.444049&1
 \end{pmatrix}.
\]
The comparisons $(1,3),(3,1),(1,4),(4,1)$ improve strictly, while all other known ratios remain unchanged. In particular, $\vw'$ internally dominates $\vw$. The induced ranking changes from $C_2>C_1>C_3>C_4$ to $C_1>C_2>C_3>C_4$.

Ignoring loops, the associated digraph, defined in Section~\ref{sec:BCC}, has arcs
\[
 (2,4),\ (3,1),\ (3,2),\ (4,1),\ (4,3).
\]
Vertices $2,4,3$ form a directed cycle, and vertex $1$ is a sink. Thus vertices $2,3,4$ cannot be reached from vertex $1$; the graph is not strongly connected.
\begin{figure}[htbp]
 \centering
 \begin{tikzpicture}[>=Stealth, every node/.style={circle,draw,minimum size=7mm}]
 \node (v1) at (0,1.5) {$1$};
 \node (v2) at (3,1.5) {$2$};
 \node (v3) at (0,0) {$3$};
 \node (v4) at (3,0) {$4$};
 \draw[->] (v2)--(v4);
 \draw[->] (v4)--(v3);
 \draw[->] (v3)--(v2);
 \draw[->] (v3)--(v1);
 \draw[->] (v4)--(v1);
 \end{tikzpicture}
 \caption{The digraph of the initial vector in Example~\ref{example:0a}. Vertex $1$ is a sink; vertices $2,3,4$ form the other strongly connected component.}
 \label{fig:1}
\end{figure}
\end{example}

\section{The incomplete BCC theorem}\label{sec:BCC}
For an IPCM $(E,\vA)$ and a positive weight vector $\vw$, define the digraph $D(\vw)=(V,A(\vw))$ by $V=[n]$ and
\[
 A(\vw)=\left\{(i,j)\in E:i\neq j,\ \frac{w_i}{w_j}\geq a_{ij}\right\}.
\]
Equivalently, an arc satisfies $y_i-y_j\geq b_{ij}$. Only known comparisons induce arcs. For each known off-diagonal comparison, at least one direction occurs, and both directions occur exactly when the ratio equals its target. A \emph{weakly connected component} is a connected component after forgetting arc directions. These components coincide with the connected components of the undirected graph of known comparisons. A singleton is strongly connected by convention.

The following result extends the graph characterization of Blanquero, Carrizosa and Conde \cite{BCC2006} to incomplete comparisons.
\begin{theorem}\label{thm:BCC}
A positive vector $\vw$ is efficient for \eqref{eq:WeightingProblem} if and only if every weakly connected component of $D(\vw)$ is strongly connected.
\end{theorem}
\begin{proof}
There are no objectives linking distinct weak components. Thus a vector is efficient globally if and only if its restriction to each component is efficient: an improvement in one component extends to the whole vector by leaving the other components unchanged. It suffices to prove the assertion for a weakly connected graph.

Suppose first that $D(\vw)$ is not strongly connected. Its condensation has a source component $S$ that is a nonempty proper subset of $V$. Weak connectivity guarantees an arc from $S$ to $V\setminus S$, while no arc enters $S$. Therefore, for each known comparison with $i\in S$ and $j\notin S$,
\[
 y_i-y_j>b_{ij}.
\]
Choose $\varepsilon>0$ smaller than the minimum of these positive gaps, and set $y'_i=y_i-\varepsilon$ for $i\in S$, leaving the other coordinates unchanged. Differences within each side of the cut do not change. Every known comparison across the cut improves strictly without crossing its target, in both reciprocal orientations. Consequently $\exp\vy'$ internally dominates $\vw$, which is therefore inefficient.

Conversely, suppose that $D(\vw)$ is strongly connected. Let $\vz\in\R^n$ and set $\delta_i=z_i-y_i$. If all $\delta_i$ are equal, all ratios and objectives are unchanged. Otherwise let
\[
 S=\{i:\delta_i=\max_k\delta_k\}.
\]
Strong connectivity gives an arc $(i,j)$ with $i\in S$ and $j\notin S$. Hence $y_i-y_j\geq b_{ij}$ and $\delta_i-\delta_j>0$, so
\[
 z_i-z_j-b_{ij}
 =(y_i-y_j-b_{ij})+(\delta_i-\delta_j)
 >y_i-y_j-b_{ij}\geq0.
\]
Thus $|z_i-z_j-b_{ij}|>|y_i-y_j-b_{ij}|$. No vector can dominate $\vy$ in \eqref{eq:LogProblem}. Theorem~\ref{thm:internal} now yields efficiency of $\vw$ for \eqref{eq:WeightingProblem}.
\end{proof}

The proof also gives a finite improvement algorithm. In any weak component that is not strongly connected, choose a source strongly connected component $S$ and decrease all its logarithmic weights by
\[
 \varepsilon=
 \min\{y_i-y_j-b_{ij}:(i,j)\in E,\ i\in S,\ j\notin S\}.
\]
Every gap in this minimum is positive. All existing arcs remain, and at least one crossing comparison becomes exact, adding a reverse arc and merging at least two strongly connected components. Each step internally improves the current vector. Repeating this operation terminates after at most $n-c$ steps, where $c$ is the number of weak components. The final vector is efficient by Theorem~\ref{thm:BCC} and, if the initial vector was inefficient, internally dominates it.

\section{The incomplete BF theorem}
Boz\'oki and F\"ul\"op \cite{BozokiFulop2018} give a linear program that tests efficiency and, when necessary, produces an efficient internally dominating vector. We extend their construction to known comparisons only.

For a fixed $\vw\in\R_{++}^n$, let
\begin{align}
 I_{<}&=\left\{(i,j)\in E:a_{ij}<w_i/w_j\right\},\label{eq:I}\\
 I_{=}&=\left\{(i,j)\in E:a_{ij}=w_i/w_j,\ i<j\right\}.\label{eq:J}
\end{align}
By reciprocity, each nonexact unordered known comparison contributes exactly one orientation to $I_{<}$; an exact comparison contributes one orientation to $I_{=}$. As before, put $y_i=\ln w_i$ and $b_{ij}=\ln a_{ij}$.

Let $C_1,\ldots,C_c$ be the connected components of the graph of known comparisons, and choose a reference vertex $r_k\in C_k$ for each component. We include the normalization $z_{r_k}=0$ to remove translation invariance in each component. The variables $z_i$ are unrestricted real numbers; the variables $s_{ij}$ are nonnegative improvement slacks. Consider
\begin{subequations}\label{eq:efficiencyLP}
\begin{align}
 \underset{\vz,\vs}{\operatorname{maximize}}\quad
 &\sum_{(i,j)\in I_{<}}s_{ij}\label{eq:LPobj}\\
 \text{subject to}\quad
 &z_i-z_j=b_{ij} &&((i,j)\in I_{=}),\label{eq:LPeq}\\
 &z_i-z_j\geq b_{ij} &&((i,j)\in I_{<}),\label{eq:LPlower}\\
 &z_i-z_j+s_{ij}\leq y_i-y_j &&((i,j)\in I_{<}),\label{eq:LPupper}\\
 &s_{ij}\geq0 &&((i,j)\in I_{<}),\label{eq:LPslack}\\
 &z_{r_k}=0 &&(k=1,\ldots,c).\label{eq:LPnorm}
\end{align}
\end{subequations}
Without the normalization constraints the optimal value and attainable ratios are unchanged, but the feasible set has unbounded translation directions.

\begin{theorem}\label{thm:LP}
The linear program \eqref{eq:efficiencyLP} has an optimal solution and a finite nonnegative optimal value. Its optimal value is zero if and only if $\vw$ is efficient for \eqref{eq:WeightingProblem}. Every optimal solution $(\vz^*,\vs^*)$ produces an efficient vector $\exp\vz^*$. If $\vw$ is inefficient, this vector internally dominates $\vw$.
\end{theorem}
\begin{proof}
Feasibility follows by setting $z_i=y_i-y_{r_k}$ for $i\in C_k$ and $\vs=\vzero$. For each $(i,j)\in I_{<}$, every feasible solution satisfies
\[
 b_{ij}\leq z_i-z_j\leq y_i-y_j,
 \qquad 0\leq s_{ij}\leq y_i-y_j-b_{ij}.
\]
Exact known comparisons impose fixed differences. Thus every known edge difference is bounded. Along a path from $r_k$ to any vertex of $C_k$, these bounds and $z_{r_k}=0$ bound that vertex's coordinate. The feasible set is consequently nonempty and compact, so the objective attains a finite maximum, which is at least zero.

The constraints say precisely that the new ratios lie between the original ratios and their targets on every known comparison. A positive slack entails a strict improvement. Conversely, any internally dominating vector, after componentwise rescaling to satisfy \eqref{eq:LPnorm}, yields a feasible solution with
\begin{equation}\label{eq:saturated}
 s_{ij}=y_i-y_j-(z_i-z_j)\qquad ((i,j)\in I_{<}),
\end{equation}
and at least one positive slack. By Theorem~\ref{thm:internal}, the optimal value is therefore zero exactly when $\vw$ is efficient.

At an optimum every slack satisfies \eqref{eq:saturated}, since otherwise it could be increased. Suppose that $\exp\vz^*$ were inefficient. By Theorem~\ref{thm:internal}, some vector $\exp\vx$ internally dominates it. Rescale this vector separately on each component so that $x_{r_k}=0$. For all $(i,j)\in I_{<}$,
\[
 b_{ij}\leq x_i-x_j\leq z_i^*-z_j^*\leq y_i-y_j,
\]
and the comparisons in $I_{=}$ remain exact. At least one inequality $x_i-x_j\leq z_i^*-z_j^*$ is strict: an originally exact comparison cannot change, and each other unordered comparison has an orientation in $I_{<}$. Taking $\bar s_{ij}=y_i-y_j-(x_i-x_j)$ gives a feasible solution with $\bar s_{ij}\geq s_{ij}^*$ for all indices and a strict inequality for at least one. This contradicts optimality. Thus $\exp\vz^*$ is efficient. When the initial vector is inefficient, positivity of the optimal value supplies strict internal dominance as well.
\end{proof}

\begin{example}\label{example:LP}
Consider the IPCM and the given weight vector from Example~\ref{example:0a}. Unlike the complete-matrix example in the Appendix of \cite{BozokiFulop2018}, the comparison $(1,2)$ and its reciprocal are unknown. Consequently there are no constraints or slack variables for this pair. The correct index sets are
\[
 I_{<}=\{(2,4),(3,1),(3,2),(4,1),(4,3)\},
 \qquad I_{=}=\varnothing.
\]
In particular, $(2,1)\notin I_{<}$. The known-comparison graph is connected, so we choose $z_1=0$. In the notation of this paper the decision variables are $z_1,\ldots,z_4$, while $y_i=\ln w_i$ are fixed data.

Table~\ref{tab:incompleteLP} specifies the LP in coefficient form, following the layout of the Appendix of \cite{BozokiFulop2018}. Lower-bound constraints are multiplied by $-1$ to display them as $\leq$ inequalities. The objective is maximization of the sum of five slacks; equivalently, one could minimize its negative. Right-hand sides are rounded to six decimal places only for display; calculations use the logarithms of the supplied weights and comparisons.

\begin{table}[htbp]
\centering
\caption{The efficiency LP for the incomplete matrix in Example~\ref{example:0a}. The nine coefficient columns correspond to four logarithmic weights and five improvement slacks.}
\label{tab:incompleteLP}
\setlength{\tabcolsep}{3.5pt}
\renewcommand{\arraystretch}{1.12}
\resizebox{\textwidth}{!}{%
\begin{tabular}{rrrrrrrrrcll}
\toprule
$z_1$&$z_2$&$z_3$&$z_4$&$s_{24}$&$s_{31}$&$s_{32}$&$s_{41}$&$s_{43}$& & RHS & Remark\\
\midrule
0&0&0&0&1&1&1&1&1&$\to$&$\max$&\eqref{eq:LPobj}, ($i,j$)\\
\midrule
0&-1&0&1&0&0&0&0&0&$\leq$&$-1.609438$&\eqref{eq:LPlower}, $(2,4)$\\
0&1&0&-1&1&0&0&0&0&$\leq$&$2.183540$&\eqref{eq:LPupper}, $(2,4)$\\
1&0&-1&0&0&0&0&0&0&$\leq$&$1.386294$&\eqref{eq:LPlower}, $(3,1)$\\
-1&0&1&0&0&1&0&0&0&$\leq$&$-1.302916$&\eqref{eq:LPupper}, $(3,1)$\\
0&1&-1&0&0&0&0&0&0&$\leq$&$1.945910$&\eqref{eq:LPlower}, $(3,2)$\\
0&-1&1&0&0&0&1&0&0&$\leq$&$-1.371719$&\eqref{eq:LPupper}, $(3,2)$\\
1&0&0&-1&0&0&0&0&0&$\leq$&$2.197225$&\eqref{eq:LPlower}, $(4,1)$\\
-1&0&0&1&0&0&0&1&0&$\leq$&$-2.114737$&\eqref{eq:LPupper}, $(4,1)$\\
0&0&1&-1&0&0&0&0&0&$\leq$&$1.386294$&\eqref{eq:LPlower}, $(4,3)$\\
0&0&-1&1&0&0&0&0&1&$\leq$&$-0.811821$&\eqref{eq:LPupper}, $(4,3)$\\
\midrule
0&0&0&0&1&0&0&0&0&$\geq$&$0$&\eqref{eq:LPslack}, $(2,4)$\\
0&0&0&0&0&1&0&0&0&$\geq$&$0$&\eqref{eq:LPslack}, $(3,1)$\\
0&0&0&0&0&0&1&0&0&$\geq$&$0$&\eqref{eq:LPslack}, $(3,2)$\\
0&0&0&0&0&0&0&1&0&$\geq$&$0$&\eqref{eq:LPslack}, $(4,1)$\\
0&0&0&0&0&0&0&0&1&$\geq$&$0$&\eqref{eq:LPslack}, $(4,3)$\\
\midrule
1&0&0&0&0&0&0&0&0&$=$&$0$&\eqref{eq:LPnorm}\\
\bottomrule
\end{tabular}}
\end{table}

For example, the first two constraint right-hand sides are
\[
 -b_{24}=-\ln5\approx-1.609437912434,
 \qquad
 y_2-y_4=\ln\frac{w_2}{w_4}\approx2.183539563423.
\]
These values must be recalculated from the weight vector in Example~\ref{example:0a}; the numerical right-hand sides in the complete-matrix Appendix cannot be reused.

\paragraph{Analytical solution and optimality.}
The upper-bound constraints for $(2,4),(4,3),(3,2)$ imply
\[
 (z_2-z_4)+s_{24}\leq y_2-y_4,\qquad
 (z_4-z_3)+s_{43}\leq y_4-y_3,\qquad
 (z_3-z_2)+s_{32}\leq y_3-y_2.
\]
Summing gives $s_{24}+s_{43}+s_{32}\leq0$. Nonnegativity yields
\[
 s_{24}=s_{43}=s_{32}=0,
\]
and all three displayed inequalities must be equalities. Hence the ratios among coordinates $2,3,4$ remain fixed in every feasible solution. Up to an overall positive scaling, every feasible weight vector can therefore be written as
\[
 (q,w_2,w_3,w_4)^\T,
 \qquad
 w_1\leq q\leq\min\{4w_3,9w_4\}.
\]
For fixed $q$, maximizing the remaining slacks gives
\[
 s_{31}=s_{41}=\ln(q/w_1).
\]
Since
\[
 9w_4=0.440807345384643
 <4w_3=0.441200055146360,
\]
the unique optimal choice up to scaling is $q^*=9w_4$.

With the normalization $z_1^*=0$, the optimal logarithmic vector is
\begin{equation}\label{eq:zstar}
 \vz^*=\begin{pmatrix}
 0\\[1pt]
 \ln\bigl(w_2/(9w_4)\bigr)\\[1pt]
 \ln\bigl(w_3/(9w_4)\bigr)\\[1pt]
 -\ln9
 \end{pmatrix}
 \approx\begin{pmatrix}
 0\\-0.013685013913\\-1.385403870207\\-2.197224577336
 \end{pmatrix}.
\end{equation}
The optimal slacks and objective value are
\begin{align}
 s_{31}^*=s_{41}^*&=\ln\frac{9w_4}{w_1}
 \approx0.082487764150,\label{eq:slackstar}\\
 s_{24}^*=s_{32}^*=s_{43}^*&=0,\nonumber\\
 \sum_{(i,j)\in I_{<}}s_{ij}^*
 &=2\ln\frac{9w_4}{w_1}
 \approx0.164975528299.\label{eq:optvalue}
\end{align}
Under the equivalent minimization convention of the original Appendix, the optimum would be $-0.164975528299$.

Exponentiating \eqref{eq:zstar} gives
\[
 \vx^*=\exp\vz^*
 =\left(1,\frac{w_2}{9w_4},\frac{w_3}{9w_4},\frac19\right)^\T.
\]
Multiplication by $9w_4$ produces
\[
 \widehat{\vw}^*=(9w_4,w_2,w_3,w_4)^\T,
\]
which differs from the original vector only in its first coordinate. To compare sum-normalized vectors, define
\begin{equation}\label{eq:wstar}
 \vw^*=\frac{\widehat{\vw}^*}{9w_4+w_2+w_3+w_4}
 \approx\begin{pmatrix}
 0.425941175\\0.420151868\\0.106580160\\0.047326797
 \end{pmatrix}.
\end{equation}
Thus $\vw^*=\vw'$ from Example~\ref{example:0a}. Normalization changes the displayed coordinates but not any ratios. Its approximation on known comparisons is
\[
 \left[\frac{w_i^*}{w_j^*}\right]_{E}\approx
 \begin{pmatrix}
 1&*&\mathbf{3.996440}&\mathbf{9}\\
 *&1&3.942121&8.877674\\
 \mathbf{0.250223}&0.253671&1&2.252004\\
 \mathbf{1/9}&0.112642&0.444049&1
 \end{pmatrix}.
\]
Exactly the four known ordered comparisons $(1,3),(3,1),(1,4),(4,1)$ improve strictly. Theorem~\ref{thm:LP} guarantees efficiency. This also follows directly from Theorem~\ref{thm:BCC}: the exact comparison $w_1^*/w_4^*=9$ adds arc $(1,4)$ to the original graph, and the cycle $1\to4\to3\to1$ connects vertex $1$ to the strongly connected set $\{2,3,4\}$. The resulting digraph is strongly connected.
\end{example}

\end{document}